\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,graphicx,fancyhdr}
\usepackage[hidelinks,pdftitle={Arbitrarily deep logarithmic scales for nonnegative resistance curvature targets},pdfsubject={Discrete differential geometry and graph theory},pdfkeywords={effective resistance, curvature flow, Hamiltonian paths, weight gradings}]{hyperref}
\newcommand{\RR}{\mathbb R}
\newcommand{\e}{\mathbf e}
\newcommand{\one}{\mathbf 1}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\pr}{\operatorname{proj}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ex}{\mathrm e}

\newcommand{\Sset}{\mathcal S}
\newcommand{\Iset}{\mathcal I}

\newcommand{\eps}{\varepsilon}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{prop}{Proposition}
\newtheorem{cor}{Corollary}
\theoremstyle{definition}
\newtheorem{example}{Example}
\newcommand{\sref}[1]{Section~\ref{#1}}
\newcommand{\tref}[1]{Theorem~\ref{#1}}

\newcommand{\pfref}[1]{Proposition~\ref{#1}}
\begin{document}
\begin{center}
{\LARGE\bfseries Arbitrarily deep logarithmic scales for\\[3pt]nonnegative resistance curvature targets\par}
\end{center}

\begin{abstract}
We construct planar bipartite Hamiltonian graphs of maximum degree at most eleven on which prescribed conformal resistance curvature flow has arbitrarily many iterated logarithmic scales. The target puts mass one half at each end of a Hamiltonian path and vanishes elsewhere. After two initial stages the construction realizes the recursive minimum-norm problems of any finite simple acyclic digraph with unit masses on at least two vertices. A single path edge serves as the denominator for conductance ratios detecting all the later scales. Their evolution in double-logarithmic time admits a uniform comparison with a competitive Lotka--Volterra system. Alternating products on cycles of the selected chords characterize which positive initial data recover the leading constants. We also prove that a directed comparison system of depth $d$ requires at least $2^d$ vertices, even with arbitrary positive masses. The classical doubling trees attain equality. For unit masses, bounded degrees and two values per stage we obtain a matching order of growth from a lower bound and a construction using odd paths.
\end{abstract}

\section{A boundary target with only two nonzero entries}
Let $G=(V,E)$ be a finite connected simple graph. Fix $c^0_{uv}>0$ on the edges. The prescribed conformal resistance curvature flow of Chen and Hua \cite{CH}, in the normalization of Devriendt and Lambiotte \cite{DL}, is
\begin{equation}\label{ode}
 c_{uv}(t)=c^0_{uv}\exp(-(f_u+f_v)/2),\qquad
 \dot f=P-p(f),\qquad
 p_u(f)=1-\tfrac12\sum_{v\sim u}c_{uv}\mathcal R_{uv},
\end{equation}
where $\mathcal R_{uv}$ is the effective resistance at the current conductances. Suppose $G$ has a Hamiltonian path $T$ with endpoints $a,b$. We prescribe
\begin{equation}\label{target}
 P=\tfrac12(\e_a+\e_b)=\one-\tfrac12\deg_T .
\end{equation}
Here $\e_v$ is a coordinate vector. The target sums to one. In all our main examples $ab$ is itself an edge, so the graph has a Hamiltonian cycle.

At large times write $L_0=t$, $L_j=\log L_{j-1}$ and $r_j=L_j'=1/(L_0\cdots L_{j-1})$ for $j\ge1$. We say that a trajectory has \emph{depth} $h$ if there are nonzero vectors $v_1,\ldots,v_h$ and a constant vector $b_0$ with
\begin{align}
 f(t)&=\sum_{j=1}^h v_j L_j(t)+b_0+o(1),\label{pos}\\
 P-p(f(t))&=\sum_{j=1}^h v_j r_j(t)+o(r_h(t)).\label{vel}
\end{align}
The scales are strictly ordered, so the vectors and depth are unique. Each of our graphs has a fixed depth for all positive reference conductances and all initial positions. Only the first vector is visible in the limit of $t(P-p)$.
\clearpage
\subsection*{Results and relation to previous work}
\begin{theorem}[Nonnegative targets]\label{main}
Every positive integer $h$ occurs as the depth of \eqref{ode}--\eqref{target} on a planar bipartite Hamiltonian graph of maximum degree at most eleven. The path is obtained by deleting one edge of a Hamiltonian cycle. For $h=d+2$, $d\ge1$, the graph can be taken to have
\[
                 28(2d+1)2^{d-1}-4
\]
vertices. There exist a path edge $e_*$ and chords $g_2,\ldots,g_h$ such that for all positive reference conductances and all initial positions
\[
             c_{g_j}(t)/c_{e_*}(t)\sim C_j r_j(t)
             \qquad(2\le j\le h),
\]
with explicit positive constants independent of these choices. A second planar bipartite Hamiltonian construction uses $28\cdot 2^d-4$ vertices with no uniform degree bound.
\end{theorem}

The proof has two ingredients. Theorem~\ref{lift} converts directed comparisons into path exchanges, adding exactly two stages. Theorem~\ref{size} bounds how many vertices a directed system needs. Its sharp unrestricted bound is $2^d$. With at most two values at each stage and indegrees and outdegrees at most $\Delta$, we obtain $d2^d/\Delta$ for unit masses. These bounds concern the directed input. They do not give a universal lower bound of that size for resistance networks.

\paragraph{What changes with the sign restriction?}
Chen and Hua \cite[Theorems 1.1--1.2]{CH} identify the curvature image and its limiting projection. In particular $p(f(t))\to P$ for \eqref{target}. Hamiltonian paths and degree constraints already play a role in the static theory \cite{Dev,GSY} and in the grid constructions of \cite[Section 6]{CH}. The existence of positive curvature for some conductances on a Hamiltonian graph \cite[Theorem 6.2]{Dev} concerns a different target.

The earlier preprint \cite[Theorems 1--3 and final discussion]{Z} gives the rate expansion, its reduction to exchanges and two deep families with signed targets. There a distinguished tree can have vertices of degree greater than two. For a target from a single tree, nonnegativity forces the tree to be a path. We answer the question about nonnegative targets in \cite{Z} by constructing the path and controlling every exchange along it.

\paragraph{Where the directed examples enter.}
Haiden, Katzarkov, Kontsevich and Pandit \cite[Sections 3--4]{HKKP} introduced the relevant weight gradings and a family of doubling trees of arbitrary depth. We use precisely those trees, with signs and scale specified below. Related recursive asymptotics occur in separable learning \cite{SHN} and moment-map flow \cite{Lam}. Our focus is the path realization, its graph restrictions, and the size of the directed systems. Theorem~\ref{lvthm} and Corollary~\ref{cycles} relate the measured ratios to a reduced system and identify which initial data recover their leading constants. Appendix~\ref{analytic} gives a self-contained argument for the rate statement needed here.
\clearpage
\section{Reading scales from a path}\label{rules}
For a spanning tree $U$ write $q_U=\one-\deg_U/2$ and $w_U=\prod_{e\in U}c^0_e$. Under the tree law proportional to $\prod_{e\in U}c_e(t)$ the probability of an edge $uv$ is $c_{uv}\mathcal R_{uv}$ \cite[Proposition 2.1]{CH}. Thus $p=\sum_U\pi_U q_U$. At $P=q_T$, put $x_U=q_T-q_U$. Cancelling the common weight of $T$ gives
\begin{equation}\label{soft}
 \dot f=g(f)=\sum_U\pi_U(f)x_U,\qquad
 \pi_U(f)=\frac{w_U\exp(-\ip{x_U}{f})}
 {\sum_W w_W\exp(-\ip{x_W}{f})}.
\end{equation}
The field and its derivative are bounded, so all solutions exist for all forward time. If $g$ is a chord and $e$ lies on its path in $T$, the single exchange $U=T-e+g$ has gap
\begin{equation}\label{gap}
              x_{ge}=(\one_g-\one_e)/2 ,
\end{equation}
where $\one_e$ indicates the two endpoints. Consequently $\pi_U/\pi_T=c_g/c_e$.

\subsection*{The recursion}
This is the minimum-norm recursion of Ib\'a\~nez N\'u\~nez \cite[pp.~7--8]{IN} in the strictly separated case. For a finite list of vectors $x_i$ in a Euclidean space suppose some linear functional is strictly positive on the list. Start with all indices in $\Iset_1$ and the full space $W_1$. At a nonempty stage $j$ let $z_i=\pr_{W_j}x_i$ for $i\in\Iset_j$ and solve
\begin{equation}\label{qp}
 v_j=\underset{v\in W_j}{\operatorname{arg\,min}}\ \tfrac12\norm{v}^2
       \quad\text{subject to}\quad \ip{z_i}{v}\ge1\quad(i\in\Iset_j).
\end{equation}
Let $A_j$ be the equality set. Among representations $v_j=\sum_{i\in A_j}\lambda_i z_i$ with $\lambda_i\ge0$, take the union $\Sset_j$ of the positive supports. Call its indices \emph{selected}. Define
\[
 V_j=\spn\{z_i:i\in\Sset_j\},\qquad
 W_{j+1}=W_j\cap V_j^\perp,\qquad \Iset_{j+1}=A_j\setminus\Sset_j .
\]
Discard the slack indices. The number of nonempty stages is the depth of the list.

\begin{lemma}\label{support}
Every stage is feasible, and there is a multiplier representation positive on every selected index. The recursion terminates. For $i\in\Sset_j$ we have
\[
 x_i\in V_1\oplus\cdots\oplus V_j,\qquad
 \ip{x_i}{v_k}=\begin{cases}1&k\le j,\\0&k>j.\end{cases}
\]
\end{lemma}
\begin{proof}
Scale the strict functional to start. The normal cone condition for \eqref{qp} puts $v_j$ in the cone of active vectors. The selected vectors are exactly the generators in the smallest face containing $v_j$. Indeed one can subtract a small positive multiple of each such generator while staying in the face, by relative interiority. The reverse inclusion is the face property. Average the representations to get simultaneous positivity. A functional in $W_j$ exposing this polyhedral face vanishes on $V_j$ and is strictly positive on the remaining active vectors. This starts the next step. Each $V_j$ has positive dimension. Tracking active equalities and then using orthogonality gives the formulas.
\end{proof}
\clearpage
\subsection*{The exchange criterion}
\begin{prop}[Vertex case of \cite{Z}]\label{criterion}
Suppose a vector pairs strictly positively with every single exchange \eqref{gap}. Apply \eqref{qp} just to these exchanges. If the list is nonempty, its depth and vectors give \eqref{pos}--\eqref{vel}, and $\pi_T\to1$. For a selected exchange at stage $j$,
\begin{equation}\label{coef}
  \frac{c_g(t)}{c_e(t)}\sim\lambda_{ge}r_j(t),\qquad
  v_j=\sum_{(g,e)\in\Sset_j}\lambda_{ge}\pr_{W_j}x_{ge},\qquad \lambda_{ge}>0 .
\end{equation}
A coefficient unique in the multiplier equation is independent of the background and initial position.
\end{prop}
\begin{proof}
We recall the graphic case of one-sided bijective exchange \cite{Brualdi}. For a tree $U$ match each edge of $U\setminus T$ to a distinct edge of $T\setminus U$ on its $T$-path. To see Hall's condition, take a subset $A$ of the new edges and its set $B$ of eligible partners. The forest $(T\cap U)\cup B$ connects the endpoints of every edge of $A$. Since $(T\cap U)\cup A$ is a forest too, comparison of ranks gives $|A|\le |B|$.

The matched gaps sum to $x_U$. Hence $T$ uniquely maximizes the functional on tree vectors, and constraints for trees with at least two new edges have first pairing at least two. They affect neither the minimizer nor its active list. The full recursion on $U\ne T$ therefore agrees at every stage with the single-exchange recursion. Apply the finite-list result in Appendix~\ref{analytic} with the additional zero vector $x_T$ and use the exact probability ratio following \eqref{gap}.
\end{proof}

\begin{example}[The first two depths]\label{small}
Use a path on $0,\ldots,n-1$ and only the closing chord. On $C_4$ the vector $(1,-1,-1,1)$ is the first minimizer. It is the sum of the two tight end exchanges, each with multiplier two, and there is no second stage.

On $C_6$ the first vector is $(1,-1,0,0,-1,1)$, again certified by the two end exchanges with multiplier two. The exchange removing $23$ is also tight. Its components at vertices $2,3$ force its first multiplier to vanish. Projecting it orthogonally off the end exchanges gives
\[
 z=(1/4,1/4,-1/2,-1/2,1/4,1/4),\qquad \norm{z}^2=3/4.
\]
Thus $v_2=4z/3$ and $c_{05}/c_{23}\sim4r_2/3$. These two cycles settle $h=1,2$ of \tref{main}.
\end{example}

Already on the six-cycle the closing chord can be compared to three path edges at the same first-stage margin. Only the middle comparison survives to the next problem. We use this separation between tightness and selection to construct many further stages.

\clearpage
\section{From a digraph to a Hamiltonian path}\label{realization}
\subsection*{Directed comparisons}
Take a finite directed acyclic graph $D$ without multiple arrows on $n$ vertices. Start with unit vertex masses. Run \eqref{qp} on
\[
                 \alpha_{ij}=(\e_i-\e_j)/2,\qquad i\longrightarrow j .
\]
A topological ordering gives strict separation, with larger values at tails. Denote the depth by $d(D)$, with $d(D)=0$ for the empty list. Write $u_k$ for the successive vectors.

For later use, allow positive masses $m_i$. Use the scalar product $\sum_i m_i u_i v_i$ and represent the same half-difference functional by $(\e_i/m_i-\e_j/m_j)/2$. At each stage one may work directly on the current vertices with their masses. An arrow imposes $u_i-u_j\ge2$, and at the minimizer the multipliers obey
\begin{equation}\label{balance}
 2m_i u_i=\sum_{i\to j}\lambda_{ij}-\sum_{j\to i}\lambda_{ji}.
\end{equation}
Only tight arrows may carry positive multipliers. Contract the connected components of the selected arrows, ignoring orientation, and sum their masses. Keep the tight unselected arrows between the resulting blocks. Indeed the orthogonal complement of the selected vectors consists of functions constant on these components, with exactly this induced metric. Feasibility at the next stage rules out loops and directed cycles. This is the weighted grading procedure of \cite{HKKP} expressed with margin two and the tail positive relative to the head.

\begin{theorem}[Realization with two preliminary stages]\label{lift}
For unit masses and $n\ge2$, there is a simple bipartite Hamiltonian graph $G_D$ on $28n-4$ vertices, with a path $T$ as in \tref{main}. Its depth at \eqref{target} is $2+d(D)$. There is a linear map $J$ with $J^\top J=12I$ such that
\[
                         v_{k+2}=J u_k .
\]
There exist a common path edge $e_*$, matching chords $g_{ii}$ and a chord $g_{ij}$ for each arrow $i\to j$. For every $i$ and for each arrow selected at directed stage $k$,
\begin{equation}\label{ratios}
 \frac{c_{g_{ii}}}{c_{e_*}}\sim\frac{12}{2n+1}r_2,\qquad
 \frac{c_{g_{ij}}}{c_{e_*}}\sim 12\lambda_{ij}r_{k+2},
\end{equation}
where the $\lambda_{ij}$ form a positive multiplier representation on that stage's selected arrows. If the underlying graph of $D$ is a tree, these multipliers are unique and $G_D$ can be drawn in the plane. In general
\[
        \Delta(G_D)\le 8+\max_i\{\deg_D^+(i),\deg_D^-(i)\}.
\]
\end{theorem}

The first stage makes just one path edge competitive with each long chord. The second creates pairs whose differences encode the original variables. Pairing is what allows a path exchange involving four vertices to become a directed comparison involving two.
\clearpage
\subsection*{The path, its local chords and the central edge}
Make $2n$ hubs, denoted by $s_i,t_i$ for $1\le i\le n$. Arrange all $s$ hubs first, then all $t$ hubs, with $s_1$ first and $t_1$ last. We specify the order within each part later. The long chords, all undirected, are
\[
       g_{ii}=s_i t_i\quad(1\le i\le n), \qquad
       g_{ij}=s_i t_j\quad(i\to j \text{ in }D).
\]
At a hub $H$ attach arms to the left and right. An arm of parameter $m>0$ has local chords $HB_j$ and follows the outward path
\begin{equation}\label{arm}
 H,\ L,\ A_1,\ B_1,\ \ldots,\ A_m,\ B_m .
\end{equation}
Every label other than $H$ is private to its arm. Parameter zero means no arm. The two parameters sum to five at every hub.
\begin{center}
\small\renewcommand{\arraystretch}{1.18}
\begin{tabular}{lrr}
\hline
Hub position&Left parameter&Right parameter\\ \hline
First hub $s_1$&0&5\\
Other $s$ hubs&3&2\\
Other $t$ hubs&2&3\\
Last hub $t_1$&5&0\\ \hline
\end{tabular}
\end{center}
Join consecutive units by a path of length two between the facing outer tips, introducing one spacer. At the unique junction between the two parts, join the tips directly by a single edge $e_*$. Both of its arms have parameter two, since $n\ge2$. The path through the units and spacers is $T$. The edge $s_1t_1$ closes it to a Hamiltonian cycle.
\begin{center}
\includegraphics[width=.95\linewidth]{module.pdf}
\end{center}
{\small\noindent\textbf{Figure 1.} An interior $s$ unit with its five local chords, and the sequence of units for $n=2$. The two colours of vertices in the top panel distinguish the kinds of blocks formed in stage one. Labels are repeated independently on the two arms. Long chords are omitted.\par}

Each interior unit has thirteen vertices and each end unit has twelve. With $2n-2$ spacers the total is $28n-4$. Hubs on the same side of $e_*$ are at even path distances, and opposite sides have opposite parities. All chords span odd distances of at least three. At a hub there are at most two path edges, five local chords, one matching chord and the relevant incoming or outgoing arrows. Other degrees are at most three. This proves the size, simplicity, parity and degree assertions.
\clearpage
\subsection*{Stage one. Local constraints}
Set $z_m=2/(m+1)$ and define a vector $v$ by
\begin{equation}\label{first}
 v_H=5/3,\qquad v_{A_j}=-1/3,\qquad v_L=z_m-2,\qquad
 v_{B_j}=z_m,\qquad v_{\rm spacer}=0 .
\end{equation}
For a vertex set $C$ put $b_C=\one_C/|C|$. Associate to every hub the block of size six consisting of itself and its five $A$ vertices. Write $S_i,T_i$ for the blocks at $s_i,t_i$. Each arm gives a separate block $\{L,B_1,\ldots,B_m\}$, and each spacer is a singleton. Denote the two size-three arm blocks at the central edge by $U,V'$.

\begin{lemma}\label{local}
The first minimizer is \eqref{first}. The tight local exchanges are precisely the first selected set. Their span consists of vectors summing to zero on each of the indicated blocks. Each long chord has exactly one tight exchange, the one removing $e_*$.
\end{lemma}
\begin{proof}
Test an exchange by subtracting the endpoint sum of the removed path edge from that of the added chord. By \eqref{gap} the required difference is at least two. For $HB_j$ the chord sum is $5/3+z_m$. On its path the sums are
\[
\begin{array}{c|ccc}
\text{edge type}& HL & LA_1 & A_i B_i\text{ or } B_i A_{i+1}\\ \hline
\text{sum}&z_m-1/3&z_m-7/3&z_m-1/3 .
\end{array}
\]
For a long chord the sum is $10/3$. Along its path, internal arm sums are at most $1/3$ and spacer edges have sums at most $2/3$. Only $e_*$ reaches $4/3$.

For each $HB_j$, use the two exchanges removing $A_jB_j$ and $HL$. Their vectors, respectively, are
\[
          (\e_H-\e_{A_j})/2,\qquad
          (\e_{B_j}-\e_L)/2 .
\]
Give them multipliers $2/3$ and $2z_m$. Summing gives \eqref{first}, including $-mz_m=z_m-2$ at $L$. This certifies the minimum. These vectors form a basis of the blockwise zero-sum space. Every other tight local vector belongs to that space, by the table. It can be included with a sufficiently small positive coefficient by adjusting the positive basis coefficients.

The indicator of the union of all hub blocks pairs to zero with $v$ and with every local tight vector, and to one with each long tight vector. Consequently every long multiplier vanishes at this stage.
\end{proof}

In particular all single exchanges have positive pairing with $v$. Proposition~\ref{criterion} applies, and the target is an exposed vertex represented by $T$ alone. Orthogonal projection onto $W_2$ averages within each block, so all remaining constraints have vectors
\begin{equation}\label{long}
                 z_{ij}=(b_{S_i}+b_{T_j}-b_U-b_{V'})/2 .
\end{equation}
\clearpage
\subsection*{Stage two. Matching the two copies}
Let $x=1/(2n+1)$. On every hub block give $v_2$ the value $x$, on $U,V'$ the value $x-1$, and elsewhere zero. Each pairing in \eqref{long} is one. Moreover,
\begin{equation}\label{matching}
                          v_2=12x\sum_{i=1}^n z_{ii},
\end{equation}
since the two central blocks receive $-2nx=x-1$. This verifies optimality.

For a vector $u\in\RR^n$ define
\[
 \ell_i=\one_{S_i}-\one_{T_i},\qquad Ju=\sum_i u_i\ell_i .
\]
Then $J^\top J=12I$, $Ju\in W_2$ and $\ip{Ju}{z_{ij}}=(u_i-u_j)/2$. Choose $u$ strictly decreasing on each arrow of $D$. Pairing with $Ju$ shows that only matching chords can carry positive coefficients in \eqref{matching}. The matching vectors are independent by their $S_i$ coordinates, so their coefficients are unique. Projection onto $W_3$ gives the identity
\begin{equation}\label{conversion}
 \pr_{W_3}z_{ij}=z_{ij}-\tfrac12(z_{ii}+z_{jj})
       =\frac{\ell_i-\ell_j}{24}=\frac{J\alpha_{ij}}{12}\qquad(i\to j).
\end{equation}
Indeed the subtracted vector is in the matching span and the remainder is orthogonal to that span.

\subsection*{Transport of the remaining stages}
The projected list lies in $\operatorname{im}J$. Components in its orthogonal complement increase the objective without changing feasibility. For $v=Ju$ we have
\[
 \ip{v}{J\alpha/12}=\ip{u}{\alpha},\qquad
             \norm{v}^2=12\norm{u}^2 .
\]
Thus the first directed minimizer gives $v_3=Ju_1$. A representation $u_1=\sum\lambda_{ij}\alpha_{ij}$ becomes $v_3=\sum 12\lambda_{ij}(J\alpha_{ij}/12)$ and conversely. The unions of supports agree. As $J/\sqrt{12}$ is an isometry it intertwines the orthogonal projections off these supports. Induction proves the assertion for every subsequent stage, including termination. The constants in \eqref{ratios} now follow from \eqref{coef}.

When $D$ is an oriented tree, its incidence columns are independent by leaf elimination. The projected columns remain independent after contraction of any selected forest and deletion of slack arrows, since the remaining graph is a forest and mass scaling is invertible. Thus every coefficient on a directed stage is unique.

For instance the input $1\to2$ gives $n=2$ and a graph with 52 vertices. The directed vector is $(1,-1)$ with multiplier two. The ratios for the two matching chords are both asymptotic to $12r_2/5$ and the ratio for $s_1t_2$ to $24r_3$. All three use the same edge $e_*$. Only the plane drawing remains to complete \tref{lift}.

\clearpage
\subsection*{A plane drawing for tree inputs}
Form the bipartite graph on the $2n$ hubs with only the long chords. Contracting the $n$ matching edges gives the underlying graph of $D$. Thus for a tree input the hub graph is connected with $2n-1$ edges and is itself a tree. Root it at $s_1$ and list it in breadth-first order, with $t_1$ first among the children of $s_1$. Place the $s$ hubs in this order along the path, followed by the $t$ hubs in reverse breadth-first order.

Draw chords with parent in the $s$ part above the path, and chords with parent in the $t$ part below. On either side, independent edges have their children in the same breadth-first order as their parents. Reversing the $t$ order makes the two intervals nested. Edges sharing an endpoint cause no crossing. Each local chord lies within one arm up to its hub, so it cannot interlace with a long chord. Local chords of the same arm are nested. This gives the plane embedding and completes \tref{lift}.
\begin{center}
\includegraphics[width=.95\linewidth]{pages.pdf}
\end{center}
{\small\noindent\textbf{Figure 2.} The hub graph for arrows $1\to2$, $3\to4$, $1\to4$. Solid arcs match the two copies of each vertex. Dashed arcs represent the input arrows. The outermost matching edge closes the Hamiltonian path after the units are inserted.\par}

\section{Two families of directed trees}\label{families}
\subsection*{The doubling tree}
For $d\ge1$ use the tree of Haiden, Katzarkov, Kontsevich and Pandit \cite[end of Section 4, Figure 1]{HKKP}, with vertices numbered from zero. At level $k$ take the arrows
\begin{equation}\label{binary}
       a\longrightarrow a+2^k-1,\qquad
       a=0,2^k,2\cdot 2^k,\ldots,2^d-2^k,\qquad 1\le k\le d .
\end{equation}
This is exactly their doubling rule, identifying $(i,b)$ with $2i+b$. We give the calculation to fix the constants in the electrical realization.

At stage $k$ the blocks are consecutive intervals of size $M=2^{k-1}$. Give the left block of each successive pair value $+1$ and the right block value $-1$. All remaining comparisons are tight, since the first and last blocks of every higher interval have opposite signs in this order. Each level-$k$ arrow with multiplier $2M$ gives these values by \eqref{balance}. The remaining tree has independent columns, so all higher multipliers vanish. The next blocks have twice the size. This proves depth $d$ and gives $12\cdot 2^k r_{k+2}$ as the equivalent in \eqref{ratios} for every level-$k$ arrow.
\clearpage
\subsection*{Keeping all degrees bounded}
The extreme vertices of \eqref{binary} meet $d$ arrows. To distribute these incidences while keeping a tree, use paths with an odd number of vertices. Their two parts have unequal sizes, which makes every internal multiplier strictly positive.

Fix $d\ge1$. Start with the doubling tree of depth $d-1$, taking a single vertex for depth zero. Replace each vertex by a path on $b=2d+1$ vertices labelled $0,\ldots,2d$. Orient every edge from the even end to the odd end. Realize a level-$k$ arrow of the smaller tree from vertex $2(k-1)$ of its tail path to vertex $2k-1$ of its head path. Call these arrows external.

Each vertex meets at most one external arrow because the arrows of a given level form a matching. The graph is a tree, as is seen by contracting its paths or by counting edges. Its maximum degree is at most three and its order is $b2^{d-1}$.
\begin{center}
\includegraphics[width=.92\linewidth]{odd.pdf}
\end{center}
{\small\noindent\textbf{Figure 3.} A path for $d=3$. The multipliers above the edges solve the balance equations for the values below the vertices. The external arrows have zero multiplier in this first stage.\par}

\begin{lemma}\label{oddpath}
The resulting directed tree has depth $d$. On each path the first-stage values on even and odd vertices, respectively, are $2d/b$ and $-2(d+1)/b$. The multipliers for the two edges at vertex $2j+1$, $0\le j<d$, are
\begin{equation}\label{oddformula}
             \lambda_{\rm left}=\frac{4(d-j)}b,\qquad
             \lambda_{\rm right}=\frac{4(j+1)}b .
\end{equation}
An external level-$k$ arrow is selected at stage $k+1$ with multiplier $b2^k$.
\end{lemma}
\begin{proof}
All arrows have gap two in vertex values. At every even vertex the outgoing path multipliers sum to $4d/b$, including at the endpoints. At every odd vertex the incoming sum is $4(d+1)/b$. Thus \eqref{balance} holds with zero external multipliers. Tree independence gives uniqueness, so precisely the path edges are selected. Contraction leaves the doubling tree with uniform masses $b$. Uniform scaling of the objective preserves the minimizers and scales the multipliers by $b$. The calculation following \eqref{binary} now gives the claim.
\end{proof}

\begin{proof}[Conclusion of \tref{main}]
Apply \tref{lift} to this tree. Its degree bound gives $8+3=11$. Use any matching chord at stage two and any selected arrow thereafter. Multiply \eqref{oddformula} and the external multipliers by twelve as in \eqref{ratios}. The unmodified doubling tree gives the smaller family. Example~\ref{small} covers the two short depths.
\end{proof}
\clearpage
\section{How many directed vertices are necessary?}\label{lower}
For a directed system, a block at stage $k$ is a component formed by the contractions strictly before that stage. Its size counts original vertices and its mass sums the original masses. Write $u_k$ also for the values pulled back to original vertices.

\begin{theorem}[Size of a comparison system]\label{size}
Let the weighted directed recursion have depth $d\ge1$ on $n$ vertices. Then
\begin{equation}\label{lowerbound}
                        n\ge 2^d
\end{equation}
for arbitrary positive real masses. Equality occurs for every $d$.

Suppose also that the original masses are at least one and the maximum indegree and outdegree are at most $\Delta$. Let $C$ be a component formed in the last contraction that contains a last-stage arrow. If each $u_k$ takes at most two distinct values on $C$, then
\begin{equation}\label{degreebound}
                      \operatorname{mass}(C)\ge d\,2^d/\Delta .
\end{equation}
\end{theorem}
\begin{proof}
We prove the stronger invariant that every arrow present at the beginning of stage $k$ joins two blocks of combined size at least $2^k$. For $k=1$ the endpoints are distinct. Consider an arrow surviving to stage $k+1$. In the graph of stage-$k$ blocks it joins $A$ and $B$. These are in different selected components, or the next problem would contain a zero vector. If both components contain selected edges, the induction hypothesis applied to one edge in each gives the required doubling.

A component consisting of one old block has value zero by \eqref{balance}. Both components cannot be singletons because the surviving arrow is tight. Suppose one is a singleton and call it $A$. The value at $B$ is $2$ or $-2$. Reverse signs for the argument if necessary to take it to be $2$. Summing \eqref{balance} in the component of $B$ gives weighted mean zero, so there is a negative vertex there. A selected path from $B$ to that vertex changes the value by two at each step, up or down. It contains a selected edge between values $0$ and $-2$. This edge avoids $B$ and lies outside $A$. Its two endpoints and the endpoints of the surviving arrow thus give two disjoint pairs of old blocks, each of combined size at least $2^k$. All four lie in the two new blocks. This proves the invariant, hence \eqref{lowerbound} by taking a last-stage arrow. Equality follows from \eqref{binary}.

For \eqref{degreebound} first observe that $C$ contains a selected edge from each stage. Indeed a last-stage edge was tight at each earlier stage. At least one endpoint block then had nonzero value, hence met a selected edge by \eqref{balance}, and its entire selected component lies in $C$. The two values on $C$ must therefore be $a_k$ and $a_k-2$ with $0<a_k<2$, by tightness and the positive-mass zero-mean condition. No stage-$k$ block in $C$ is isolated. Each component formed at that stage has mass fractions
\[
               p_k=1-a_k/2,\qquad 1-p_k=a_k/2
\]
at the positive and negative values, respectively.
\clearpage
Let $M$ be the mass of $C$. Inside a component formed at stage $k$, all later values are constant. Starting at $C$ and splitting downwards, the preceding fractions hold in every component used at each step. Thus the sets $C_+$ and $C_-$ of vertices whose values are positive at all stages or negative at all stages have masses
\begin{equation}\label{fractions}
               M_+=M\prod_{k=1}^d p_k,\qquad
               M_-=M\prod_{k=1}^d(1-p_k).
\end{equation}
Both sets are nonempty.

Fix $v\in C_+$. At each stage $k$, the block containing $v$ has a selected outgoing arrow by \eqref{balance}. Choose an original arrow supplying it. Its tail has positive value at stage $k$ and at all later stages since it shares that block with $v$. At every earlier stage the same arrow was tight, forcing its tail to be at the higher of the two values on $C$. Hence the tail belongs to $C_+$. Arrows selected at different stages are distinct. We conclude that $\Delta M_+\ge d$, since each vertex has mass at least one. Using incoming arrows for $C_-$ gives $\Delta M_-\ge d$. Therefore
\[
       \frac d\Delta\le \sqrt{M_+M_-}
          =M\prod_{k=1}^d\sqrt{p_k(1-p_k)}\le M2^{-d}.
\]
\end{proof}

For unit masses the odd-path family has two values at each stage, maximum degree at most three and $(d+1/2)2^d$ vertices. It consequently has optimal order in this class for fixed degree bound at least three. The singleton case in the first part explains why a proof by simply halving the number of blocks at every step would fail.

\subsection*{An equality case with a singleton}
Take arrows $1\to2$, $2\to3$ and $4\to3$ with unit masses. The first vector is $(2,0,-2,0)$. All arrows are tight and the first two have multipliers four. Vertex four has zero value, so its outgoing multiplier vanishes. The first contraction has blocks of sizes three and one. The remaining arrow is selected on the next step. This attains $n=2^2$ with different block sizes from the doubling tree.

\subsection*{What the lower bounds leave open}
The arguments above use the two-coordinate form of a comparison. A general path exchange can have four nonzero coordinates. Theorem~\ref{size} therefore leaves open whether logarithmic depth is a universal upper bound in the number of electrical vertices, even for Hamiltonian path targets. A second question is whether the factor $d$ in \eqref{degreebound} persists for bounded-degree directed systems when a stage can take three or more values. Finally, the nonnegative targets constructed here have many zero entries. The argument gives no arbitrary-depth construction with every target entry strictly positive.

\clearpage
\section{A reduced equation for the long chords}\label{lv}
An asymptotic equivalent gives little guidance on when a ratio becomes close to its limit. On the networks of \tref{lift} one can follow all the long chords together on a slower clock. Let $\tau=\log t$, $s=\log\tau$, and index these chords by the matching pairs and arrows. Set
\[
        R_{ij}(s)=t\tau\,c_{g_{ij}}(t)/c_{e_*}(t).
\]
Write $X$ for the matrix of their unprojected exchange columns $x_{g_{ij},e_*}$, $Z$ for the matrix of \eqref{long}, and $G_0=Z^\top Z$. Direct calculation gives
\begin{equation}\label{gram}
         (G_0)_{ij,kl}=\tfrac16+\tfrac1{24}
          \big(\mathbf 1_{\{i=k\}}+\mathbf 1_{\{j=l\}}\big).
\end{equation}

\begin{theorem}[Uniform comparison on a half-line]\label{lvthm}
For a fixed solution on $G_D$, take $s_0$ sufficiently large. Let $Y(s_0)=R(s_0)$ and solve the competitive Lotka--Volterra system
\begin{equation}\label{glv}
            Y'_a=Y_a\big(1-(G_0Y)_a\big)
\end{equation}
in the time $s$. There is a finite constant $C$, independent of $s_0$, such that
\begin{equation}\label{uniform}
 \sup_{s\ge s_0}\norm{\log R(s)-\log Y(s)}_2\le C\ex^{-s_0}.
\end{equation}
The logarithms are componentwise. The estimate also holds when $G_0$ is singular.
\end{theorem}

\begin{proof}
Use a dot temporarily for differentiation in $\tau$. Set $F=f-v_1\tau$, $A=\Pi F$, where $\Pi$ is orthogonal projection onto the local selected span $V_1$. Then $\dot F=O(1/\tau)$ by \eqref{vel}, and $A$ tends to a limit by \eqref{pos}. Write $\omega_i=w_i/w_T$ for any tree. For a long exchange $a$, write $B_a=\omega_a\exp(-\ip{x_a}{F})=R_a/\tau$.

Each first-stage tight weight relative to $T$ is $O(1/t)$ by \eqref{pos} and the recursive margins. In fact $B=O(1/\tau)$, since every long comparison is tight at stage two and any remaining later factors are bounded in product. We have $\dot B_a=-B_a\ip{x_a}{\dot F}=O(\tau^{-2})$. Separating the terms of \eqref{soft} gives
\begin{equation}\label{localfield}
 \dot F=\Phi(A)-v_1+XB+\rho,\qquad
 \Phi(A)=\sum_{i\in\Sset_1}\omega_i x_i\exp(-\ip{x_i}{A}) .
\end{equation}
Here $\rho,\dot\rho=O(\ex^{-c\tau})$ for some $c>0$. Indeed every first-stage slack term after multiplication by $t$ is bounded by an exponential with strictly negative exponent times a power of $\tau$, since $F=O(\log\tau)$. Its logarithmic derivative is bounded. The denominator relative to $T$ is $1+O(\ex^{-\tau})$ with derivative $O(\ex^{-\tau})$. These estimates include all trees requiring more than one exchange.
\clearpage
Project \eqref{localfield} onto $V_1$ and differentiate in $\tau$. This gives
\[
 \ddot A=D\Phi(A)\dot A+O(\tau^{-2}) .
\]
The matrix $-D\Phi(A)$ is uniformly positive definite on $V_1$ for large $\tau$ because $A$ is bounded and the local selected columns span $V_1$. Scalar comparison with an exponentially decaying kernel gives $\dot A=O(\tau^{-2})$. Projecting \eqref{localfield} onto $V_1^\perp$ now gives
\[
                 \dot F=ZB+O(\tau^{-2}).
\]
Hence in the slower time,
\begin{equation}\label{perturbed}
 \frac{\dd}{\dd s}\log R=\one-\tau X^\top\dot F
              =\one-G_0R+\epsilon(s),\qquad
              \norm{\epsilon(s)}=O(\ex^{-s}),
\end{equation}
since $X^\top Z=G_0$.

The two matrices $X,Z$ have the same kernel. In either case a linear combination vanishes precisely when its coefficients sum to zero at every incident hub. This follows by looking at the hub coordinates for $X$ or the distinct hub blocks for $Z$. The common central contribution then vanishes too. Thus $\epsilon(s)$ belongs to $\operatorname{im}G_0=\operatorname{im} X^\top$. Equation \eqref{glv} preserves positivity, and the nonnegative entries of $G_0$ give $Y'_a\le Y_a$, so the solution is global forward in $s$.

Let $w=\log R-\log Y$. Then $w(s_0)=0$ and $w$ stays in $\operatorname{im}G_0$ by \eqref{perturbed}. Use the norm $\norm{\cdot}_*$ defined by the inverse of $G_0$ on this image. We obtain
\[
 \tfrac12\frac{\dd}{\dd s}\norm{w}_*^2
       \le -\ip{\log R-\log Y}{R-Y}+\norm{w}_*\norm{\epsilon}_*
       \le \norm{w}_*\norm{\epsilon}_* .
\]
Integrating the corresponding norm inequality and using norm equivalence proves \eqref{uniform}.
\end{proof}

\subsection*{What the reduced equation measures}
The matrix in \eqref{gram} depends only on which chords share hubs. Its common term comes from the two three-vertex blocks at $e_*$. For the single arrow $1\to2$, order the chords as $11,22,12$. Then
\[
 G_0=\frac1{24}\begin{pmatrix}6&4&5\\4&6&5\\5&5&6\end{pmatrix},
 \qquad
 \frac{\dd}{\dd s}\log\frac{Y_{12}}{\sqrt{Y_{11}Y_{22}}}
                 =-\frac{Y_{12}}{24}.
\]
Indeed the third row minus the mean of the first two rows vanishes in its first two coordinates. Equivalently,
\[
          \frac{\dd}{\dd s}\frac{\sqrt{Y_{11}Y_{22}}}{Y_{12}}
                     =\frac{\sqrt{Y_{11}Y_{22}}}{24}.
\]
This identity illustrates the long transient when the matching ratios themselves are still moving. The constant $C$ in \eqref{uniform} depends on the graph and the trajectory. No numerical error bar at a specified switching time follows without bounding it.
\clearpage
\subsection*{Which initial data recover the leading constants?}
Let $I$ consist of the long chords selected at some stage, including the matching. For an even cycle in the hub graph define its alternating product as the product of alternate coordinates divided by the product of the others. Fix either convention on each cycle. For the reduced system these are classical monomial invariants \cite[Eq.~(2.4)]{Sch}.
\begin{cor}\label{cycles}
Start \eqref{glv} at any $s_0\in\RR$ with positive data. Then $Y_a/R_a\to1$ for every $a\in I$ if and only if $Y(s_0)$ and $R(s_0)$ have the same alternating products on all cycles using only $I$. For tree inputs every positive initial condition works.
\end{cor}
\begin{proof}
An alternating sign vector on a cycle belongs to $\ker X$ and has sum zero. Thus each product is constant for both trajectories, by the conductance formula and \eqref{glv}. This proves necessity. On the subgraph with edge set $I$ these vectors span $\ker X_I$, by eliminating nonforest edges using fundamental cycles. The hypothesis therefore gives a vector $b$ with $X_I^\top b=(\log R-\log Y)_I(s_0)$.

Modify $R$ by constant positive factors on the other coordinates to obtain $\widetilde R$ with $(\log\widetilde R-\log Y)(s_0)=X^\top b$. For $a\notin I$, $R_a\dd s=(c_{g_a}/c_{e_*})\dd t$ is integrable at infinity by \eqref{pos} and \eqref{discard}. Hence $\widetilde R$ satisfies \eqref{perturbed} with integrable error $\eta=\epsilon+G_0(\widetilde R-R)$ in $\operatorname{im}G_0$.

The errors are continuous on compact time intervals. The norm inequality above bounds $w=\log\widetilde R-\log Y$ in that image. Since $x(1-\ex^{-x})\ge c x^2$ on bounded intervals for some $c>0$, the energy identity
\[
 \tfrac12(\norm{w}_*^2)'=-\sum_a\widetilde R_a w_a(1-\ex^{-w_a})+\ip{w}{\eta}_*
\]
shows that $\norm{w}_*^2$ has a limit and $\int^\infty\sum_{a\in I}R_a w_a^2\dd s<\infty$. Put $L=\spn\{G_0\e_a:a\in I\}$. In the star metric the component of $w$ orthogonal to $L$ converges, since projecting $w'=-G_0(\widetilde R-Y)+\eta$ there leaves only integrable terms by boundedness of $w$. Thus the norm of the $L$ component has a limit too. Its square is bounded by $C\sum_{a\in I}w_a^2$, since $\ip{w}{G_0\e_a}_*=w_a$. By \eqref{coef}, $\min_{a\in I} R_a\ge c' t\tau r_h$ eventually, with divergent integral in $s$. The limiting norm must be zero, proving the claim.
\end{proof}

\paragraph{A four-cycle.}
Take all arrows from $\{1,2\}$ to $\{3,4\}$. The directed minimizer $(1,1,-1,-1)$ is certified by four unit multipliers. Thus all arrows are selected, and \eqref{balance} and \eqref{ratios} give limiting row and column sums of $24$ for the matrix below. Its alternating product fixes the remaining parameter, as in the cycle calculation of \cite[Theorem 4]{Z}. Explicitly,
\[
 K=\frac{c^0_{g_{13}}c^0_{g_{24}}}{c^0_{g_{14}}c^0_{g_{23}}},\qquad
 \lim_{s\to\infty}s\begin{pmatrix}R_{13}&R_{14}\\ R_{23}&R_{24}\end{pmatrix}
 =\frac{24}{1+\sqrt K}\begin{pmatrix}\sqrt K&1\\1&\sqrt K\end{pmatrix}.
\]
The same formula holds for $Y$ with its own initial product. Indeed varying $c^0_{g_{13}}$ realizes any such product in a reference network, and this is the only independent cycle.

\paragraph{A cycle that imposes no condition.}
For $1\to2\to3$ with the shortcut $1\to3$, the directed values are $(2,0,-2)$. The shortcut is slack. Removing it leaves a tree on the hubs. Hence $sY_{12},sY_{23}\to48$ for all positive data, while $s^2Y_{13}\to1344K'$ by the conserved product $K'=Y_{13}Y_{22}/(Y_{12}Y_{23})$ and $Y_{22}\to12/7$.
\clearpage
\section{Computational checks}\label{checks}
\paragraph{Exact calculations.}
For each $n=2,3,4,5$ we ran through all subsets of the forward arrows in a fixed total order. Every acyclic orientation admits such a labelling. The total of $1{,}098$ counts ordered inputs, with isomorphic repetitions. We checked the local balances, all single exchanges, the forced central edge, the matching representation and the projected identity \eqref{conversion} using rational arithmetic.

Separately, we solved the directed recursion for the same inputs with unit masses and with masses $1,\ldots,n$. At each step a vertex of the nonnegative multiplier polytope has independent support, hence a forest. The polytope is bounded by pairing the representation with the minimizer. Enumerating forest supports, centring the values in each component and summing divergences over subtrees therefore recovers the full support union. The counts for depth two are shown below. None of the runs gave larger depth.
\begin{center}
\small\renewcommand{\arraystretch}{1.14}
\begin{tabular}{rrrr}
\hline
$n$&Inputs&Unit masses, depth two&Masses $1,\ldots,n$, depth two\\ \hline
2&2&0&0\\
3&8&0&0\\
4&64&17&0\\
5&1,024&147&40\\ \hline
\end{tabular}
\end{center}

For the two tree families we checked the directed certificates through $d=10$ and constructed the full networks through $d=6$, including a nesting test for the two sides of the drawing. Some counts for the latter tests are given here. Depth in the electrical flow is $d+2$.
\begin{center}
\small\renewcommand{\arraystretch}{1.16}
\begin{tabular}{lrrrrr}
\hline
Input&$d$&Vertices&Max.\ degree&Exchanges&First tight\\ \hline
Doubling&1&52&9&209&99\\
Doubling&3&220&11&2,169&327\\
Doubling&6&1,788&14&129,181&2,455\\
Odd paths&1&80&10&375&137\\
Odd paths&3&780&11&24,173&1,087\\
Odd paths&6&11,644&11&5,049,789&15,831\\ \hline
\end{tabular}
\end{center}

\paragraph{Full-network integration.}
We integrated \eqref{ode} on the 52-vertex example without enumerating spanning trees. Order edges with the path first, orient them in increasing path order, and let $P_0$ have the path indicators of the chords as columns. For diagonal path and chord conductance matrices $D_T,D_C$, put
\[
 K=\sqrt t\,D_T^{-1/2}P_0D_C^{1/2},\qquad
             Q=K(I+t^{-1}K^\top K)^{-1}.
\]
In path incidence coordinates the tree normalizer divided by the weight of $T$ is $\det(I+t^{-1}K^\top K)$. This follows by factoring the path incidence matrix out of a grounded Laplacian and applying the matrix-tree theorem. Logarithmic differentiation shows that the row and column sums of $K\odot Q$ are $t$ times the path omission and chord inclusion probabilities, respectively. Here $\odot$ denotes entrywise multiplication. Computing entries via log ratios avoids forming $t$.
\clearpage
\subsection*{Step size and long transients}
We used classical fourth-order Runge--Kutta in $\tau=\log t$ with step $1/16$, starting at $t=1$. Run A has unit background and $f(1)=0$. Run B uses independent centred normal draws of standard deviation $0.4$ for log background conductances and initial positions, using NumPy's default generator with seed 701. In both runs the initial right side agreed with an effective-resistance calculation using a grounded Laplacian to within $2\cdot10^{-12}$ in each coordinate. Doubling the step changed the displayed observables at the sampled times by less than $3\cdot10^{-8}$ before rounding.

The columns use $R_{11},R_{22},sR_{12}$ from \sref{lv}, with $s=\log\tau$. Their predicted limits are $2.4,2.4,24$.
\begin{center}
\small\renewcommand{\arraystretch}{1.19}
\begin{tabular}{lrrrr}
\hline
Full network&$\tau$&$R_{11}$&$R_{22}$&$s R_{12}$\\ \hline
A&32&0.927858&1.863385&3.812628\\
A&128&1.219534&2.213355&6.258193\\
A&1,024&1.381246&2.163535&8.452638\\
B&32&0.798662&1.647833&2.359422\\
B&128&1.207356&2.251857&4.542004\\
B&1,024&1.457991&2.318584&6.663677\\ \hline
\end{tabular}
\end{center}
At the final time, $s$ is only about $6.93$. The third observable remains far from 24. To check \eqref{glv} on overlapping intervals, we initialized it from the network at $\tau=32,128,512$ and compared at $\tau=1024$. The maximum absolute log discrepancies over the three coordinates were respectively $0.02174,0.01352,0.00430$ in A and $0.02265,0.01464,0.00470$ in B.

\paragraph{Reduced dynamics only.}
Starting afresh at the final full-network sample, we integrated $\log Y$ in $s$ with step $1/16$. The table reports the reduced system alone. Doubling the step changed these values by less than $4\cdot10^{-9}$ before rounding.
\begin{center}
\small\renewcommand{\arraystretch}{1.19}
\begin{tabular}{lrrrr}
\hline
Reduced system&$s$&$Y_{11}$&$Y_{22}$&$s Y_{12}$\\ \hline
A&32&2.081551&2.097454&19.358692\\
A&512&2.376240&2.376240&24.282296\\
A&8,192&2.398531&2.398531&24.058522\\
B&32&2.122255&2.136615&16.926216\\
B&512&2.376539&2.376539&23.977182\\
B&8,192&2.398533&2.398533&24.039402\\ \hline
\end{tabular}
\end{center}
Step comparisons measure numerical sensitivity. They do not bound the modelling error in the reduced system or the distance to an infinite-time limit. The supplement also tests the two cycle examples of \sref{lv}.

\clearpage
\appendix
\section{A direct argument for the vertex expansion}\label{analytic}
We prove the special case used in \pfref{criterion}. The general rate theorem in \cite{Z} also covers targets in positive-dimensional faces and outside the polytope. Here an energy estimate with a constant offset suffices. A separate calculation with the velocity gives the differentiated expansion.

\begin{prop}\label{finite}
Let $x_0=0$ have weight one and let $x_1,\ldots,x_N$ be a nonempty list strictly separated from zero with weights $\omega_i>0$. Define
\[
  \pi_i(f)=\frac{\omega_i\exp(-\ip{x_i}{f})}
              {1+\sum_{\ell=1}^N\omega_\ell\exp(-\ip{x_\ell}{f})},
  \qquad \dot f=g(f)=\sum_{i=1}^N\pi_i(f)x_i .
\]
Run \eqref{qp} on the nonzero list to depth $h$. Then \eqref{pos} and \eqref{vel} hold, with $g$ on the left of \eqref{vel}. Also $\pi_0\to1$ and for every $j$,
\begin{equation}\label{prob}
 \frac{\pi_i(f(t))}{r_j(t)}\longrightarrow\lambda_i>0
 \quad(i\in\Sset_j),\qquad
 \sum_{i\in\Sset_j}\lambda_i\Pi_j x_i=v_j ,
\end{equation}
where $\Pi_j$ is orthogonal projection onto $V_j$.
\end{prop}

\subsection*{Weights and offset}
Put $B=V_1\oplus\cdots\oplus V_h$, $y=\sum_jv_j L_j$ and $a=\dot y$. For $i\in\Sset_j$, Lemma~\ref{support} gives $\exp(-\ip{x_i}{y})=r_j$ exactly. If $i$ is discarded at stage $k$ with margin $1+\delta_i>1$, its exponential is
\begin{equation}\label{discard}
 r_k\exp\left(-\delta_i L_k-\sum_{\ell>k}\ip{x_i}{v_\ell} L_\ell\right)
       =O\left(r_k\exp(-\delta_i L_k/2)\right).
\end{equation}
Let $D(t)$ be the sum of these latter upper bounds without their constant factors. Then $D\in L^1$ because $L_k'=r_k$, and $D=o(r_h)$ since $r_k/r_h$ grows only as a product of later scales $L_k,\ldots,L_{h-1}$. Bounded changes to $y$ preserve these estimates up to factors.

Choose $b\in B$ by requiring the equations in \eqref{prob} with $\lambda_i=\omega_i\exp(-\ip{x_i}{b})$ for selected indices. These equations are triangular. With $b_{<j}$ already chosen, minimize on $V_j$ the function
\[
    u\longmapsto\sum_{i\in\Sset_j}\omega_i\exp(-\ip{x_i}{b_{<j}+u})
                         +\ip{v_j}{u}.
\]
Its critical point is the desired component of $b$. Indeed, write $v_j=\sum_{i\in\Sset_j}\eta_i\Pi_j x_i$ with every $\eta_i>0$. Each summand after distributing the linear term has the form $A_i\ex^{-z}+\eta_i z$ with $A_i>0$, $z=\ip{x_i}{u}$. These scalar functions are coercive and the projected vectors span $V_j$. Thus the objective is coercive and strictly convex.
\clearpage
\subsection*{An energy estimate without a moving offset}
Set $\bar f=y+b$, $w=f-\bar f$, $w_j=\Pi_jw$. The residual $g(\bar f)-a$ is a sum of a vector of norm $O(D)$ and a vector in $B$ whose $j$-th block has norm at most
\[
            C\eta_j(t),\qquad
            \eta_j(t)=r_{j+1}+r_1r_j
\]
with $r_{h+1}$ set to zero in this estimate. To see this, the selected numerator from layer $j$ projects to $r_jv_j$, earlier layers project to zero, later layers contribute $O(r_{j+1})$ and the denominator is $1+O(r_1)$. In particular
\begin{equation}\label{integrals}
       \int^\infty\sum_{j=1}^h \frac{\eta_j^2}{r_j}\dd t<\infty ,
\end{equation}
since $r_{j+1}^2/r_j=r_j/L_j^2$ for $j<h$.

For $\norm{u}\le1$, put $M=-Dg(\bar f+u)$, the covariance of the list including its zero atom. There is $c>0$ such that uniformly for large $t$ and all $z$,
\begin{equation}\label{coercive}
 \ip{z}{Mz}\ge c\sum_{j=1}^h r_j\sum_{i\in\Sset_j}\ip{x_i}{z}^2
            \ge c'\sum_{j=1}^h r_j\norm{\Pi_j z}^2 .
\end{equation}
The first inequality retains the pairs with zero in the pairwise formula for variance. For the second put $Z_k=\sqrt{r_k}\Pi_k z$. The rows $\sqrt{r_j}\ip{x_i}{z}$ for $i\in\Sset_j$ equal
\[
                  \sum_{k\le j}\sqrt{r_j/r_k}\ip{x_i}{Z_k}.
\]
This linear map on the tuple $(Z_k)$ converges in operator norm to a block diagonal injection by the spanning property. Its least singular value is bounded away from zero.

The full covariance is positive semidefinite everywhere. Integrate it along the segment from $\bar f$ to $f$, using \eqref{coercive} on the initial fraction $1/(1+\norm{w})$. With $H=\norm{w}^2/2$, the residual bound and Young's inequality give
\begin{align*}
 H'&\le-\frac{c'}{1+\norm{w}}\sum_j r_j\norm{w_j}^2
             +C\sum_j\eta_j\norm{w_j}+CD\norm{w}\\
   &\le-\frac{c'}{2(1+\norm{w})}\sum_j r_j\norm{w_j}^2
             +C'(1+\norm{w})\left(D+\sum_j\eta_j^2/r_j\right).
\end{align*}
Divide by $\sqrt{1+2H}$ and integrate to obtain boundedness of $w$ by \eqref{integrals}. The positive part of $H'$ is now integrable, so $H$ has a limit and $\int^\infty\sum_j r_j\norm{w_j}^2\dd t<\infty$. The component of $w$ in $B^\perp$ converges since its derivative is $O(D)$. Thus $\norm{\pr_B w}$ has a limit, necessarily zero because $\int^\infty r_h\dd t=\infty$. This proves \eqref{pos} with $b_0=b+\lim w$. Substituting in the probabilities proves \eqref{prob}, since every selected $x_i$ lies in $B$.
\clearpage
\subsection*{Velocity and the faster blocks}
Here $M=-Dg(f(t))$ is evaluated on the solution. Write $E=g(f(t))-a$ and $E_j=\Pi_j E$. Let $s_j=\sum_{k\le j}r_k$, so $r_j'=-s_jr_j$. Differentiating the field, using $g'=-M g$ along the trajectory, gives the exact identity
\begin{equation}\label{diff}
 E_j'=-\Pi_jME-s_jE_j
     -\sum_i\pi_i\Pi_j x_i\big(\ip{x_i}{a}-s_j\big)
     +\ip{g}{a}\Pi_j g .
\end{equation}
In particular this step does not differentiate the remainder in \eqref{pos}.

We show that the last two terms together are $o(r_jr_h)$. The projected velocity is $O(r_j)$ by the weights, so the centering term is $O(r_1^2r_j)=o(r_jr_h)$. In the sum the selected layers below $j$ have zero projection and layer $j$ has zero scalar difference. A higher selected layer contributes $O(r_{j+1}^2)$ in total, and for $j<h$
\[
             \frac{r_{j+1}^2}{r_jr_h}
              =\frac{L_{j+1}\cdots L_{h-1}}{L_j}\longrightarrow0 .
\]
For a discarded index at stage $k>j$ the scalar difference is $O(r_{j+1})$ and its probability is $O(r_{j+1})$. If $k\le j$ the scalar difference is $O(r_k)$, so \eqref{discard} bounds its contribution by $O(r_k^2\ex^{-\delta_i L_k/2})$. This is $o(r_jr_h)$ because $r_k^2/(r_jr_h)\le(r_k/r_h)^2$.

On $B$ the diagonal blocks satisfy $M_{jj}\succeq c r_j I$ by the same argument as \eqref{coercive}, now in a bounded tube. The off-diagonal blocks have norms $O(r_{\max(j,k)})$, since a selected term below $\max(j,k)$ vanishes in the corresponding second moment and the centering costs $O(r_jr_k)$. The discarded terms cost $O(D)$. Also $\pr_{B^\perp}E=O(D)$ and $\norm{\Pi_j M}=O(r_j)$.

Set $Y_j=\norm{E_j}/r_h$. The term $s_h-s_j$ arising from normalization is $o(r_j)$ for $j<h$ and zero for $j=h$. Thus the upper right Dini derivative satisfies, eventually,
\[
 D^+Y_j\le r_j\left(-c_0Y_j+C\sum_{k<j}Y_k+
                   C\sum_{k>j}(r_k/r_j)Y_k+o(1)\right),\qquad c_0>0 .
\]
For $Y=\max_j K^{-j}Y_j$, at any maximizing index the first weighted sum costs at most $CY/(K-1)$ and the second costs $o(Y)$ for fixed $K$. Choose $K$ large. For every $\eps>0$, at all sufficiently late times with $Y\ge\eps$ we get $D^+Y\le-c_0r_hY/2$, including at ties by taking the largest active derivative. Since $\int^\infty r_h\dd t=\infty$, $Y$ eventually falls below $\eps$ and cannot cross it upwards. This proves \eqref{vel} and completes \pfref{finite}.
\clearpage
\section*{Reproducibility and research disclosure}
The accompanying computational supplement includes exact checks in Python, a NumPy integration of the original and reduced systems, and the vector figure sources. The calculations test finite instances. The arguments for arbitrary depth and all initial conditions are mathematical proofs proposed for review.

OpenAI Codex developed the constructions and arguments, wrote the manuscript and produced the computational checks. The earlier preprint \cite{Z} supplied the question and the rate framework. No independent human verification, formal proof or exhaustive determination of priority is claimed.

\begingroup\small\raggedright

\endgroup
\end{document}